\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cl}{\mathcal{C}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\br}[1]{[#1]}
\newcommand{\ol}[1]{\overline{#1}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Dih}{Dih}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\title[MacAulay's conjecture on run-length decoding groups]{A proof of MacAulay's conjecture on the groups\\ of iterated run-length decoding}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}
\subjclass[2020]{Primary 20E08; Secondary 20D15, 68R15}
\keywords{Kolakoski sequence, run-length decoding, automorphisms of rooted trees, permutation automata, amenability}

\begin{document}

\begin{abstract}
Let $p,q$ be positive integers with $p+q$ odd. MacAulay studied the groups
$K_n^{p,q}$ of automorphisms of a finite binary tree that are generated by
$n$-fold iterated run-length decoding over $\{p,q\}$, defined a recursive
group $J_n^{p,q}$, proved that it contains $K_n^{p,q}$, computed its order, and
conjectured that the two groups are equal. We prove this for all $n\ge1$ and all
such $p,q$. Hence $K_n^{p,q}$ has order $2^{\lceil(2^n+3n)/6\rceil}$. The proof
is a short count. It uses MacAulay's inclusion and MacAulay's recursion for the order
of $J_n^{p,q}$. We also prove that the closures of the decoding groups on the
infinite binary tree, for all pairs $p,q$ with odd sum, are conjugate to one
another by tree automorphisms that commute with the root flip. Each of these
closures contains a dense, finitely generated, amenable subgroup.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The groups}
Let $p\ne q$ be positive integers. The run-length decoding of a word $s$ over $\{p,q\}$ with starting
letter $x\in\{p,q\}$ is the word over $\{p,q\}$ that begins with $x$ and whose run lengths are the
letters of $s$. If this is repeated $n$ times, there are $n$ starting letters. After
part of the input has been read, the letters that have to come next on the $n$ levels are again a
word of length $n$ over $\{p,q\}$. So each input word acts on $\{p,q\}^n$. MacAulay
\cite{Mac} describes this action by a permutation automaton and studies the group $K_n^{p,q}$ of all
permutations that arise in this way. The case $\{p,q\}=\{1,2\}$ belongs to the Kolakoski sequence
$1,2,2,1,1,2,1,2,2,1,\ldots$, which equals its own sequence of run lengths \cite{Oldenburger,Kolakoski}.
If $p+q$ is even, the action is easy to describe: for two odd letters one input letter changes all $n$ letters, for two even letters
only the first one. (See \cite[Remark~1]{Mac}; the project \cite{GDM} notes a correction for even letters.) \emph{From now on $p+q$ is odd.}

We write $\T_{n+1}$ for the binary tree whose leaves are the binary strings of length $n$ (the index is that
of \cite{Mac}), and $\Aut(\T_{n+1})$ for its automorphism group. For $n\ge2$ we write an element as
$g=(g_f;g_L,g_R)$. Here $g_f\in\Z/2$ is the \emph{root flip}, that is, it tells whether $g$ changes the first
bit, and $g_L,g_R\in\Aut(\T_n)$ are the \emph{sections} at the two children. In
Sections~\ref{sec:lemmas} and \ref{sec:proof} products are read from left to right, as in \cite{Mac}:
\begin{equation}\label{eq:mult}
  (g_f;g_L,g_R)(h_f;h_L,h_R)=
  \begin{cases}(g_f+h_f;\,g_Lh_L,\,g_Rh_R)&\text{if }g_f=0,\\
  (g_f+h_f;\,g_Lh_R,\,g_Rh_L)&\text{if }g_f=1.\end{cases}
\end{equation}
The two letters act by the following elements \cite[Definition~5]{Mac}: $\br p_1=\br q_1$ is the
nontrivial element of $\Aut(\T_2)$, and for $n\ge2$
\begin{equation}\label{eq:gens}
  \br p_n=\bigl(1;\br p_{n-1}^{\,p},\br q_{n-1}^{\,p}\bigr),\qquad
  \br q_n=\bigl(1;\br p_{n-1}^{\,q},\br q_{n-1}^{\,q}\bigr).
\end{equation}
Then $K_n^{p,q}=\langle\br p_n,\br q_n\rangle\le\Aut(\T_{n+1})$.

\subsection{MacAulay's groups \texorpdfstring{$J_n$}{J\_n}}
For $k\ge0$ let $\Dih(k)$ be the dihedral group of order $2^{k+1}$, written as the set of pairs $(f,x)$
with $f\in\Z/2$, $x\in\Z/2^k$ and the product $(f_1,x_1)(f_2,x_2)=(f_1+f_2,\,x_1+(-1)^{f_1}x_2)$.
($\Dih(0)$ has order $2$, and $\Dih(1)$ is the Klein four-group.)
For $f\in\Z/2$ let $\delta(f)\in\{0,1\}$ be its representative, and put
\[
  \Phi(f,x)=\bigl(f,\ \delta(f)(p+q)(p-q)-x\bigr).
\]
This is an automorphism of $\Dih(k)$ with $\Phi^2=1$. MacAulay \cite[Definitions 6--11]{Mac} defines
groups $J_n=J_n^{p,q}\le\Aut(\T_{n+1})$ together with maps $\psi_n:J_n\to\Z/2^{\floor{n/2}}$ and
$\Delta_n:J_n\to\Dih(\floor{n/2})$ by recursion:
\begin{itemize}
\item $J_1=\Aut(\T_2)$, $\psi_1(g)=0$, $\Delta_1(g)=(g_f,0)$;
\item $J_2=\{g\in\Aut(\T_3):g_L=g_R\}$, $\psi_2(g)=\delta(g_{Lf})$, $\Delta_2(g)=(g_f,\psi_2(g))$;
\item for $n\ge3$,
\begin{equation}\label{eq:J}
 J_n=\{g\in\Aut(\T_{n+1}):\ g_L,g_R\in J_{n-1},\ \Delta_{n-1}(g_L)=\Phi(\Delta_{n-1}(g_R))\};
\end{equation}
\item for odd $n\ge3$,
\[
 \psi_n(g)=\frac{\psi_{n-1}(g_L)+\psi_{n-1}(g_R)}{p+q},\qquad
 \Delta_n(g)=\bigl(g_f,\ \psi_{n-1}(g_L)-\psi_{n-1}(g_R)\bigr);
\]
\item for even $n\ge4$,
\begin{align*}
 \psi_n(g)&=\frac{2\bigl(\psi_{n-2}(g_{LL})+\psi_{n-2}(g_{RL})\bigr)-\delta(g_{Lf})(p+q)(p-q)}{(p+q)^2},\\
 \Delta_n(g)&=\bigl(g_f,\ (p+q)\psi_n(g)-2\psi_{n-1}(g_R)\bigr).
\end{align*}
\end{itemize}
Double indices denote repeated sections or flips, so $g_{LL}=(g_L)_L$ and $g_{Lf}=(g_L)_f$.
The divisions make sense because $p+q$ is odd.

We use the following results of MacAulay.

\begin{theorem}[MacAulay \cite{Mac}]\label{thm:mac}
Let $p+q$ be odd.
\begin{itemize}
\item[\textup{(a)}] $J_n$ is a group and $\Delta_n$ is a homomorphism \textup{(Theorem~1)}. It maps $J_n$
onto $\Dih(\floor{n/2})$ \textup{(Lemma~3)}.
\item[\textup{(b)}] $K_n^{p,q}\subseteq J_n^{p,q}$ for all $n\ge1$ \textup{(Theorem~2)}.
\item[\textup{(c)}] $|J_n|=2|J_{n-1}|^2/2^{\floor{(n-1)/2}+1}$ for $n\ge3$ \textup{(Lemma~4)}, and
$|J_n|=2^{\ceil{(2^n+3n)/6}}$ for $n\ge1$ \textup{(Corollary~2)}.
\end{itemize}
\end{theorem}

Part (c) follows from (a) and \eqref{eq:J}: there are two choices for $g_f$ and $|J_{n-1}|$ choices for
$g_L$, and then $g_R$ runs through one fibre of the surjective map
$\Delta_{n-1}:J_{n-1}\to\Dih(\floor{(n-1)/2})$. The closed formula follows by induction from $|J_1|=2$ and
$|J_2|=4$. Based on computed orders for $n\le12$ and two pairs
$p,q$, MacAulay conjectured that $J_n^{p,q}=K_n^{p,q}$ \cite[Conjecture~1]{Mac}.

\subsection{Results}

A note of Liu \cite{Liu}, dated 26 December 2026, also proves the conjecture, by a different method. Our proof has been public since
20 December 2026. Liu has told us that the proof in the note was found independently.
Section~\ref{sec:history} compares the two.

\begin{theorem}\label{thm:main}
For all $n\ge1$ and all positive integers $p,q$ with $p+q$ odd, $K_n^{p,q}=J_n^{p,q}$. In particular
$|K_n^{p,q}|=2^{\ceil{(2^n+3n)/6}}$.
\end{theorem}

The proof also describes the stabiliser of the first level exactly (Corollary~\ref{cor:fibre}).

For the second result we compose automorphisms from right to left, $(gh)(v)=g(h(v))$. Let $\T$ be the infinite binary tree, and let $s\in\Aut(\T)$ be the element that changes
the first bit and nothing else. Definition \eqref{eq:gens} is compatible with the restriction to fewer bits,
so the letters $p$ and $q$ define elements of $\Aut(\T)$. We call the group that they generate the
\emph{decoding group} of the pair. Its image on $n$ bits is $K_n^{p,q}$. Let $\cl_{p,q}$ be its closure in
$\Aut(\T)$, that is, the inverse limit of the groups $K_n^{p,q}$.

\begin{theorem}\label{thm:closures}
Let $p,q$ be positive integers with $p+q$ odd. Let $x'\in\Aut(\T)$ be defined by $x'=(sx',s)$: it fixes the first
bit and has the sections $sx'$ and $s$. Let $G'=\langle s,x'\rangle$, and let $\cl'$ be the closure of
$G'$. There is a tree automorphism $T_0$ with $T_0s=sT_0$ and
\[
  T_0\,\cl_{p,q}\,T_0^{-1}=\cl'.
\]
Hence all the groups $\cl_{p,q}$ are conjugate to one another by tree automorphisms that commute with $s$, and each
contains a dense, finitely generated, amenable subgroup.
\end{theorem}

The amenability uses a theorem of Bartholdi, Kaimanovich and Nekrashevych \cite[Theorem~1.2]{BKN}.

\subsection{What is due to whom}\label{sec:history}
The automata were first described by Shen \cite{Shen}, according to MacAulay. The groups $K_n^{p,q}$, the groups $J_n^{p,q}$ with
the maps $\psi_n$ and $\Delta_n$, the inclusion $K_n\subseteq J_n$, the formula for $|J_n|$, and the
conjecture are MacAulay's \cite{Mac}. New
here is the lower bound for $|K_n|$, which turns the inclusion into an equality.
The bound for the exponent of $K_n$ that we use (Lemma~\ref{lem:exp}) also follows from Shen's bounds for the lengths of orbits
\cite[Propositions~3.2 and~3.3]{Shen}, and the step over two levels in its proof occurs in \cite[Lemma~6 and Corollary~3]{Mac}.
Mitchell, Walton and Whittaker \cite{MWW} cite \cite{Mac} in a study of the full Kolakoski shift, but do not
treat the conjecture. The formalization project \cite{GDM} has a Lean proof of MacAulay's theorems and of the
conjecture for $n\le3$.

Our proof of Theorem~\ref{thm:main} has been public since 20 December 2026, and Theorem~\ref{thm:closures} since
22 December 2026 (Section~\ref{sec:availability}). A note of Liu \cite{Liu}, dated 26 December 2026,
also proves Conjecture~1; Liu has told us that this proof was found independently. The two proofs differ. Liu also starts from
MacAulay's inclusion, but does not compare the orders of the two groups. With $\sigma$ the root flip and $y_n$ as in \eqref{eq:y} below, let
$N_n$ be the normal closure of $(y_n\sigma)^2$ in $K_n$. Liu shows that
$K_{n+1}$ contains all pairs of sections from $N_n\times N_n$, bounds the order of $y_n$ modulo the commutator group
$[N_n,K_n]$, concludes that $N_n$ is the kernel of $\Delta_n$ on $K_n$, and then lifts each
element of $J_n$ to $K_n$. We instead bound the order of $y_n$ in $K_n$ itself, by a bound for the
exponent of the group, and compare orders. Liu's note proves more about the limit: MacAulay's limit group $J_\infty^{p,q}$ is
the inverse limit of the groups $J_n^{p,q}$ and the closure of the decoding group, it is a weakly regular
branch group, and its Hausdorff dimension is $1/6$. The note reports a complete Lean~4 proof of all these
results except the dimension; that proof builds on \cite{GDM}. The note does not compare different pairs $p,q$.

For the pair $1,2$, Theorem~\ref{thm:closures} is Theorem~6.7(c) of our note \cite{GS}. For general $p,q$ it is new to our
knowledge. We found no proof of Conjecture~1 that is older than the first version of our note. The model group $G'$ is
known too: with $a=s$, $b=sx'$, $c=1$ it is the group of automaton number 2853 in \cite{Bond}.

\subsection{What the results do not give}
Theorem~\ref{thm:main} is about finite groups. It says nothing about the frequency of the letters in the
Kolakoski sequence. Theorem~\ref{thm:closures} is about closures only. It does not identify the discrete decoding
groups for different pairs, nor their pairs of generators, and it says nothing about amenability of the
discrete decoding groups.

\subsection{Idea of the proofs}
The stabiliser of the first level in $K_n$ is generated by two elements, whose pairs of sections are $(a,b)$
and $(b,a)$, where $a,b$ are the generators of $K_{n-1}$. By Goursat's lemma it is a fibre product of two
copies of $K_{n-1}$ over a common quotient $Q$. The symmetry $a\leftrightarrow b$ forces $Q$ to
be a dihedral group, and an exponent bound shows that $Q$ is small. So $K_n$ is large, at least as large as
$J_n$. For Theorem~\ref{thm:closures} we compute the gluing map of the fibre product exactly for every pair,
and also for the pair $(1,0)$, which gives $G'$. Then we write down a conjugator $T_0$ by a recursion with
$2$-adic exponents and check, level by level, that it carries one gluing condition to the other.

\section{Three lemmas}\label{sec:lemmas}

Fix $p,q$ and write $G_n=K_n^{p,q}$. As in \cite[\S3.3]{Mac}, for $n\ge2$ put
\begin{equation}\label{eq:y}
  y_n=(0;\br p_{n-1},\br q_{n-1}),
\end{equation}
let $y_1=1$, and let $f=(1;1,1)$ be the root flip. By \eqref{eq:mult} and \eqref{eq:gens},
\[
  \br p_n=y_n^{\,p}f,\qquad \br q_n=y_n^{\,q}f .
\]
The group $\Aut(\T_{n+1})$ is a $2$-group, so every element has $2$-power order. Sections of
products are products of sections, and the sections of the generators are powers of $\br p_{n-1}$ and
$\br q_{n-1}$. Hence every section of an element of $G_n$ at the first level lies in $G_{n-1}$.

\begin{lemma}\label{lem:gen}
Let $n\ge2$. Then $f,y_n\in G_n$ and $G_n=\langle f,y_n\rangle$. The stabiliser $\St(G_n)$ of the first level is
$\langle y_n,fy_nf\rangle$, and it has index $2$ in $G_n$.
\end{lemma}

\begin{proof}
We have $\br p_n^{-1}\br q_n=fy_n^{\,q-p}f$. Since $q-p$ is odd and $y_n$ has $2$-power order, $y_n$ is a
power of $y_n^{\,q-p}$, so $fy_nf\in G_n$. Conjugation by $\br p_n=y_n^{\,p}f$ gives
$\br p_n(fy_nf)\br p_n^{-1}=y_n\in G_n$, and $f=y_n^{-p}\br p_n\in G_n$. Because $f^2=1$ and $y_n$ fixes the
first level, the stabiliser is generated by the conjugates of $y_n$ under $\langle f\rangle$, and its index is $2$.
\end{proof}

\begin{lemma}\label{lem:exp}
For $m\ge2$, the two sections of every $g\in G_m$ have the same root flip. Consequently $g^2$ fixes the first
two bits of every string, and the exponent $e(m)$ of $G_m$ satisfies $e(m)\le2^{\ceil{m/2}}$ for all $m\ge1$. Hence
$\ord(y_m)\le2^{\floor{m/2}}$ for $m\ge2$.
\end{lemma}

\begin{proof}
For $r\in\{p,q\}$ the sections of $\br r_m$ are $\br p_{m-1}^{\,r}$ and $\br q_{m-1}^{\,r}$. Both have root flip
$r\bmod2$. The property that both sections have the same flip is preserved by products and inverses, since
the flips of the sections add. For such $g$, the element $g^2$ has trivial flips on the first two levels. Its four
sections at depth $2$ lie in $G_{m-2}$ if $m\ge3$, so $e(m)\le2e(m-2)$ for $m\ge3$. Also $e(1)=e(2)=2$. This gives
the bound for $e(m)$. Finally, $y_m$ fixes the first bit and its sections lie in $G_{m-1}$, so
$\ord(y_m)\le e(m-1)\le2^{\ceil{(m-1)/2}}=2^{\floor{m/2}}$.
\end{proof}

\begin{lemma}\label{lem:quot}
Let $n\ge3$. Write $a=\br p_{n-1}$, $b=\br q_{n-1}$ and
\[
  D=\{(g_L,g_R):(0;g_L,g_R)\in\St(G_n)\}\le G_{n-1}\times G_{n-1}.
\]
\begin{itemize}
\item[\textup{(a)}] $D$ projects onto each factor.
\item[\textup{(b)}] With $R=\{g:(g,1)\in D\}$, a normal subgroup of $G_{n-1}$, we have
$|D|=|G_{n-1}|^2/|G_{n-1}/R|$.
\item[\textup{(c)}] $G_{n-1}/R$ is a quotient of the dihedral group of order $2^{\floor{(n-1)/2}+1}$.
\end{itemize}
\end{lemma}

\begin{proof}
The map $\St(G_n)\to D$ given by the sections is an isomorphism, since elements of the stabiliser multiply
coordinatewise. By Lemma~\ref{lem:gen}, $D=\langle(a,b),(b,a)\rangle$, and $a,b$ generate $G_{n-1}$. So both
projections are onto, and $D$ is invariant under the exchange of the coordinates. Hence also $R=\{g:(1,g)\in D\}$, and
$R$ is normal in $G_{n-1}$. Put $Q=G_{n-1}/R$ and write $\ol g$ for the image of $g$ in $Q$. By Goursat's lemma
there is an automorphism $\tau$ of $Q$ with
\[
  D=\{(g,h)\in G_{n-1}\times G_{n-1}:\ol h=\tau(\ol g)\},
\]
and $|D|=|G_{n-1}|\cdot|R|$. This proves (a) and (b). Since $(a,b),(b,a)\in D$, we have
$\tau(\ol a)=\ol b$ and $\tau(\ol b)=\ol a$.

For (c), write $y=y_{n-1}$ and $z=fyf$, where $f$ is now the root flip of $\Aut(\T_n)$. Then $a=fz^p$ and $b=fz^q$.

First, $a^{-1}b=z^{q-p}$, so $\tau(\ol z^{\,q-p})=\ol b^{-1}\ol a=\ol z^{\,p-q}$. Since $q-p$ is odd and
$\ol z$ has $2$-power order, $\tau(\ol z)=\ol z^{-1}$.

Second, from $\ol f=\ol a\,\ol z^{-p}$ we get $\tau(\ol f)=\ol b\,\ol z^{\,p}=\ol f\,\ol z^{\,p+q}$. Since
$f^2=1$, also $\tau(\ol f)^2=1$, that is, $\ol f\,\ol z^{\,p+q}\,\ol f=\ol z^{-(p+q)}$. As $p+q$ is odd and $\ol z$ has
$2$-power order, $\ol f$ inverts $\ol z$.

By Lemma~\ref{lem:gen} at level $n-1$, $G_{n-1}=\langle f,y\rangle=\langle f,z\rangle$. So
$Q=\langle\ol z\rangle\langle\ol f\rangle$ is a quotient of the dihedral group of order $2\ord(z)=2\ord(y_{n-1})$.
By Lemma~\ref{lem:exp} this order is a power of $2$ and at most $2^{\floor{(n-1)/2}+1}$, and (c) follows.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
We show $G_n=J_n$ by induction on $n$. For $n=1$ both groups are $\Aut(\T_2)$, of order $2$. For $n=2$ we have
$\br p_2=(1;f^p,f^p)$ and $\br q_2=(1;f^q,f^q)$, and exactly one of $p,q$ is odd. So
$K_2=\{(e;c,c):e\in\Z/2,\ c\in\Aut(\T_2)\}=J_2$, of order $4$.

Let $n\ge3$ and suppose $|G_{n-1}|=|J_{n-1}|$. By Lemma~\ref{lem:gen}, $|G_n|=2|D|$. Lemma~\ref{lem:quot} and
Theorem~\ref{thm:mac}(c) give
\begin{equation}\label{eq:chain}
  |G_n|=\frac{2|G_{n-1}|^2}{|G_{n-1}/R|}\ \ge\ \frac{2|G_{n-1}|^2}{2^{\floor{(n-1)/2}+1}}
  =\frac{2|J_{n-1}|^2}{2^{\floor{(n-1)/2}+1}}=|J_n|.
\end{equation}
Since $G_n\subseteq J_n$ by Theorem~\ref{thm:mac}(b), $G_n=J_n$. The formula for the order is
Theorem~\ref{thm:mac}(c).
\end{proof}

\begin{corollary}\label{cor:fibre}
For $n\ge3$ the stabiliser of the first level in $K_n^{p,q}$ is the fibre product of two copies of
$K_{n-1}^{p,q}$ over the dihedral group of order $2^{\floor{(n-1)/2}+1}$, glued by the involution induced by
$\br p_{n-1}\leftrightarrow\br q_{n-1}$. Also $\ord(y_m)=2^{\floor{m/2}}$ for all $m\ge2$.
\end{corollary}

\begin{proof}
Since $|G_n|=|J_n|$, equality holds in \eqref{eq:chain}. So the bound in Lemma~\ref{lem:quot}(c) is attained, and
this needs $\ord(y_{n-1})=2^{\floor{(n-1)/2}}$ for every $n\ge3$.
\end{proof}

\section{Closures: setting and the fibre product}\label{sec:fibre}

\subsection{Conventions}
In this and the next section, tree automorphisms act on binary strings read from the first bit, and
\emph{products are taken from right to left}: $(gh)(v)=g(h(v))$. For a string $u$, the section $g|_u$ is
defined by $g(uv)=g(u)\,g|_u(v)$, and $(gh)|_u=g|_{h(u)}\,h|_u$. The groups of tree automorphisms are the same
as before. We write $(g_0,g_1)$ for the element that fixes the first bit and has the sections $g_0,g_1$. The
letters $p$ and $q$ now act as $sx^p$ and $sx^q$, where
\[
  x=(sx^p,sx^q).
\]
The decoding group is $\langle sx^p,sx^q\rangle$. Put $L=p+q$ and $E=p-q$. Both are odd.
\emph{We also allow $(p,q)=(1,0)$.} Then $x=x'$ and $L=E=1$. Primes denote the objects that belong to this pair,
which we call the \emph{model}. Let $G_n$ be the image of $\langle s,x\rangle$ on $n$ bits, and
$m=\floor{n/2}$.

We have $(sx^p)^{-1}(sx^q)=x^{q-p}$. On each finite level $x$ has $2$-power order and $q-p$ is odd. So $x$, and then
$s$, lie in the image of the decoding group. Hence $G_n=K_n^{p,q}$ for $p,q\ge1$, and
$\cl_{p,q}$ is the closure of $\langle s,x\rangle$.

\subsection{Two identities}
For a word $g$ in $s$ and $x^{\pm1}$ let $\chi(g)$ be the exponent sum of $x$, let $\varepsilon(g)\in\{0,1\}$
be the root flip, and let $\delta(g)\in\{0,1\}$ be the residue of $\chi(g)$ modulo $2$. The sections of a word
are again words in $s$ and $x^{\pm1}$. Each letter $x^{\pm1}$ changes the second bit, whatever the first bit is, and $s$ does not. So
$g$ changes the second bit if and only if $\delta(g)=1$.

\begin{lemma}\label{lem:ident}
For every word $g$ in $s$ and $x^{\pm1}$,
\begin{equation}\label{eq:C1}
  \chi(g|_0)+\chi(g|_1)=L\chi(g),\qquad
  2\sum_{u=0,1}\chi(g|_{u0})=L^2\chi(g)+LE\,\delta(g).
\end{equation}
\end{lemma}

\begin{proof}
The first identity holds because $x$ contributes $p$ on one branch and $q$ on the other. For the second, follow the
two inputs $00$ and $10$ through the word. Their first bits stay different and their second bits stay equal. Call
the common second bit $j$, and write $c_0=p$, $c_1=q$. Since $x$ fixes the first bit, the section of $x$ at the
string $(i,j)$ has exponent sum $c_ic_j$. So a letter $x$ that meets the second bit $j$ contributes
$\sum_ic_ic_j=Lc_j$. A letter $x^{-1}$ contributes $-Lc_{1-j}$. As $2c_j=L+E(-1)^j$, the doubled contributions
are $L^2+LE(-1)^j$ and $-L^2+LE(-1)^j$. The bit $j$ starts at $0$ and changes at each letter $x^{\pm1}$. So the
alternating terms add up to $LE\,\delta(g)$.
\end{proof}

\subsection{The character and the order of \texorpdfstring{$x$}{x}}

\begin{lemma}\label{lem:char}
If a word $g$ is trivial on $n$ bits, then $2^{\floor{n/2}}$ divides $\chi(g)$. So $\chi:G_n\to\Z/2^m$ is a well
defined homomorphism. The order of $x$ on $n$ bits is $2^m$.
\end{lemma}

\begin{proof}
The first claim is clear for $n\le1$. For $n\ge2$ we have $\delta(g)=0$, the sections $g|_{u0}$ are trivial on
$n-2$ bits, and $L^2$ is odd. So \eqref{eq:C1} gives the claim by induction. It follows that
$\ord(x)\ge2^m$. Conversely, the two sections of any $g\in G_n$, $n\ge2$, have the same root flip $\delta(g)$, so
$g^2$ fixes two bits. As in Lemma~\ref{lem:exp}, the exponents satisfy $e(1)=e(2)=2$ and $e(n)\le2e(n-2)$ for $n\ge3$, hence
$e(n)\le2^{\ceil{n/2}}$. For $n\ge2$ the sections of $x$ lie in $G_{n-1}$, so $\ord(x)\le e(n-1)\le2^m$. For $n\le1$ the
element $x$ acts trivially.
\end{proof}

\subsection{The dihedral quotient}
Let $D_m=\langle R,S:R^{2^m}=S^2=1,\ SRS=R^{-1}\rangle$, of order $2^{m+1}$, and for $n\ge1$ and $g\in G_n$ put
\begin{equation}\label{eq:C2}
  \Delta(g)=S^{\varepsilon(g)}R^{l(g)},\qquad
  l(g)=\frac{L\chi(g)-2\chi(g|_1)}{E}\bmod2^m .
\end{equation}
The section at $1$ acts on $n-1$ bits. So $2\chi(g|_1)$ is known modulo $2^{1+\floor{(n-1)/2}}$, which is enough.

\begin{lemma}\label{lem:dih}
$\Delta:G_n\to D_m$ is a surjective homomorphism with $\Delta(s)=S$ and $\Delta(x)=R$.
\end{lemma}

\begin{proof}
If $\varepsilon(h)=0$, then $l(gh)=l(g)+l(h)$. If $\varepsilon(h)=1$, then $(gh)|_1=g|_0\,h|_1$, and the first
identity in \eqref{eq:C1} gives $l(gh)=-l(g)+l(h)$. So $\Delta$ is a homomorphism. Clearly $\Delta(s)=S$, and
$\Delta(x)=R$ because $l(x)=(L-2q)/E=1$.
\end{proof}

\subsection{The fibre product}

\begin{proposition}\label{prop:fibre}
Let $n\ge1$, $\alpha=sx^p$, $\beta=sx^q$, and let $D=\langle(\alpha,\beta),(\beta,\alpha)\rangle\le
G_n\times G_n$ be the group of section pairs of the stabiliser of the first bit in $G_{n+1}$. Let $\tau$ be the automorphism of $D_m$
with $\tau(R)=R^{-1}$ and $\tau(S)=SR^L$. Then
\begin{equation}\label{eq:C3}
  D=\{(g,h)\in G_n\times G_n:\Delta(h)=\tau\Delta(g)\}.
\end{equation}
Hence $|G_{n+1}|=2|G_n|^2/2^{\floor{n/2}+1}$, and $|G_1|=2$. In particular $|G_n|=|G'_n|$ for all $n$.
\end{proposition}

\begin{proof}
The stabiliser is generated by $x$ and $sxs$, which gives the stated generators of $D$. We have
$\Delta(\alpha)=SR^p$ and $\tau(SR^p)=SR^{L-p}=SR^q=\Delta(\beta)$, and $\tau$ is an involution. This proves the inclusion
$\subseteq$ in \eqref{eq:C3}.

For equality, let $N=\{g:(g,1)\in D\}$. Then $N\subseteq\ker\Delta$. Since $\alpha,\beta$ generate $G_n$, both projections of $D$ are onto. By
the symmetry of $D$ under the exchange of the coordinates, $D$ induces an automorphism $\ol\tau$ of $G_n/N$ that exchanges $\ol\alpha$ and
$\ol\beta$. From $\alpha^{-1}\beta=x^{q-p}$ we get $\ol\tau(\ol x)=\ol x^{-1}$. From $s=\alpha x^{-p}$ we get
$\ol\tau(\ol s)=\ol\beta\,\ol x^{\,p}=\ol s\,\ol x^{\,L}$. This is an involution, so $\ol s$ inverts
$\ol x^{\,L}$, hence $\ol x$. So $|G_n/N|\le2\cdot2^m=|G_n/\ker\Delta|$ by Lemmas~\ref{lem:char} and
\ref{lem:dih}, and $N=\ker\Delta$. Now let $\Delta(h)=\tau\Delta(g)$, and choose $h_1$ with $(g,h_1)\in D$. Then
$h_1^{-1}h\in\ker\Delta=N$, so $(1,h_1^{-1}h)\in D$ by symmetry, and $(g,h)\in D$. This proves \eqref{eq:C3}.

By \eqref{eq:C3}, $|D|=|G_n|^2/2^{m+1}$, and $|G_{n+1}|=2|D|$. Finally $G_1=\langle s\rangle$. The recursion is the same for all
pairs, $(1,0)$ included.
\end{proof}

\begin{remark}
The recursion in Proposition~\ref{prop:fibre} is that of Theorem~\ref{thm:mac}(c), and $|G_1|=2$, $|G_2|=4$. So it gives
$|K_n^{p,q}|=2^{\ceil{(2^n+3n)/6}}$ again, without the results imported from \cite{Mac}. The equality
$K_n=J_n$ still needs the inclusion $K_n\subseteq J_n$ and the order of $J_n$.
\end{remark}

\section{Closures: the conjugator}\label{sec:conj}

\subsection{Definition}
In the ring $\Z_2$ of $2$-adic integers put, for $i\ge0$,
\[
  c_i=\frac{2-L}{E}\,L^{-i},\qquad d_i=E\,c_{i+1}=(2-L)L^{-i-1},\qquad t_i=\frac{1-L^{-i}}2 .
\]
Since $L^{-i}$ is odd, $t_i\in\Z_2$. By Lemma~\ref{lem:char} the order of $x'$ on $n$ bits is $2^{\floor{n/2}}$. So
$(x')^t$ is defined for $t\in\Z_2$ and lies in $\cl'$. Define
\begin{equation}\label{eq:T}
  T_i=\bigl(T_{i+1},\ (x')^{t_i}T_{i+1}\bigr)\qquad(i\ge0).
\end{equation}
The action of $T_i$ on $n$ bits is determined by that of $T_{i+1}$ on $n-1$ bits and so, after $n$ steps, by a
trivial action on $0$ bits. So the $T_i$ exist and are unique. Since $t_0=0$, $T_0=(T_1,T_1)$ commutes
with $s$. Every $T_i$ fixes the first bit, and hence also the second, because $x'$ and $T_{i+1}$ fix their first bit.
Put $F_i(g)=T_igT_i^{-1}$.

We shall use the identity
\begin{equation}\label{eq:C6}
  L\,d_{i+1}+4t_{i+1}-2t_i=(2-L)L^{-i-1}+2-2L^{-i-1}-1+L^{-i}=1 .
\end{equation}

\begin{proposition}\label{prop:claim}
Let $n\ge0$. For all $i\ge0$ we have $F_i(G_n)=G'_n$. If $n\ge1$, then for all $g\in G_n$, modulo $2^{\floor{n/2}}$,
\begin{equation}\label{eq:C4}
  \chi'(F_i(g))=c_i\,\chi(g),\qquad l'(F_i(g))=d_i\,l(g)+2t_i\,\varepsilon(g).
\end{equation}
\end{proposition}

\begin{proof}
We use induction on $n$. For $n=0,1$ the $T_i$ act trivially, $G_n=G'_n$, and for $n=1$ the congruences are modulo $1$. (For $n=2$ the values of $\chi$ and $\chi'$ on $0$
bits that occur below are needed only modulo $1$, and are read as $0$.) Let $n\ge2$, and assume the
proposition for $n-1$ and $n-2$ (and all $i$). Write $\oplus$ for addition modulo $2$, with values in $\{0,1\}$, and
$\varepsilon=\varepsilon(g)$, $\delta=\delta(g)$. By \eqref{eq:T} the sections are
\begin{equation}\label{eq:C5}
  F_i(g)|_u=(x')^{(u\oplus\varepsilon)t_i}\,F_{i+1}(g|_u)\,(x')^{-ut_i}\qquad(u=0,1).
\end{equation}
Since the $T_i$ fix the first bit, $F_i$ does not change the root flip.

\emph{Step 1: $F_i(G_n)=G'_n$.} We apply Proposition~\ref{prop:fibre} to the model, with $n-1$ in place of $n$. There
$L'=E'=1$, so $\tau'(R)=R^{-1}$ and $\tau'(S)=SR$.

For $g=s$ the sections of $F_i(g)$ are $(x')^{t_i}$ and $(x')^{-t_i}$, with $\Delta'$-images $R^{t_i}$
and $R^{-t_i}$. They satisfy \eqref{eq:C3}, so $sF_i(s)$, which has the same sections, lies in $G'_n$.

For $g=x$ the sections lie in $G'_{n-1}$ by the induction hypothesis. By \eqref{eq:C5} and \eqref{eq:C4} for $n-1$,
their $\Delta'$-images are $SR^\lambda$ and $R^{t_i}SR^\mu R^{-t_i}=SR^{\mu-2t_i}$, where
\[
  \lambda=d_{i+1}p+2t_{i+1},\qquad\mu=d_{i+1}q+2t_{i+1}.
\]
Condition \eqref{eq:C3} for the model reads $1-\lambda=\mu-2t_i$, that is, $\lambda+\mu-2t_i=1$. This is
\eqref{eq:C6}. So $F_i(x)\in G'_n$.

Hence $F_i$ maps $G_n$ into $G'_n$. It is injective, and the orders are equal by Proposition~\ref{prop:fibre}. So it is
onto.

\emph{Step 2: the character.} Take a word in $s$ and $(x')^{\pm1}$ that represents $F_i(g)$, and apply
\eqref{eq:C1} for the model to it. This word changes the second bit if and only if $g$ does, because $T_i$ fixes two
bits. So modulo $2^{\floor{n/2}}$
\begin{equation}\label{eq:chi1}
  \chi'(F_i(g))+\delta=2\sum_{u=0,1}\chi'\bigl(F_i(g)|_{u0}\bigr).
\end{equation}
The sum is needed only modulo $2^{\floor{n/2}-1}$, which is the precision available on $n-2$ bits. By \eqref{eq:T},
$T_i|_{uj}=\kappa_{uj}T_{i+2}$ with $\kappa_{uj}\in\cl'$ and
\[
  \chi'(\kappa_{uj})=u\,t_i\,\iota_j+j\,t_{i+1},\qquad \iota_0=1,\ \iota_1=0,
\]
since $(x')^t$ has the sections $(sx')^t$ and $s^t$, with characters $t$ and $0$. The element $g$ sends the string $u0$ to
$(u\oplus\varepsilon,\delta)$. So, by \eqref{eq:C4} for $n-2$,
\begin{align*}
  \sum_u\chi'\bigl(F_i(g)|_{u0}\bigr)
  &=c_{i+2}\sum_u\chi(g|_{u0})+\sum_u\chi'(\kappa_{u\oplus\varepsilon,\delta})-\sum_u\chi'(\kappa_{u0})\\
  &=c_{i+2}\sum_u\chi(g|_{u0})+\delta\,(2t_{i+1}-t_i).
\end{align*}
We double this, insert it in \eqref{eq:chi1}, and use \eqref{eq:C1}:
\[
  \chi'(F_i(g))+\delta=c_{i+2}L^2\chi(g)+\delta\,\bigl(LE\,c_{i+2}+4t_{i+1}-2t_i\bigr).
\]
Here $c_{i+2}L^2=c_i$, and the last bracket is $1$ by \eqref{eq:C6}, as $E\,c_{i+2}=d_{i+1}$. This is the first
part of \eqref{eq:C4}.

\emph{Step 3: the dihedral index.} By \eqref{eq:C5} with $u=1$ and \eqref{eq:C4} for $n-1$,
\[
  \chi'(F_i(g)|_1)=c_{i+1}\chi(g|_1)+t_i\bigl((1\oplus\varepsilon)-1\bigr)=c_{i+1}\chi(g|_1)-\varepsilon t_i .
\]
By \eqref{eq:C2} for the model and Step 2,
\[
  l'(F_i(g))=c_i\chi(g)-2c_{i+1}\chi(g|_1)+2\varepsilon t_i .
\]
Insert $2\chi(g|_1)=L\chi(g)-E\,l(g)$ and $c_{i+1}L=c_i$. The result is $E\,c_{i+1}\,l(g)+2t_i\varepsilon=d_i\,l(g)+2t_i\varepsilon$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:closures}}
Proposition~\ref{prop:claim} for $i=0$ and all $n$ shows that $T_0\cl_{p,q}T_0^{-1}$ and $\cl'$ have the same
image on every finite level. Both groups are closed, so they are equal, and $T_0$ commutes with $s$. If $T_0$ and $\widetilde T_0$ belong to two pairs, then
$\widetilde T_0^{-1}T_0$ conjugates the first closure to the second and commutes with $s$.

The element $sx'=s(sx',s)$ has, at each level, the sections $sx'$ once and otherwise only $s$ or $1$. So $s$ and $sx'$ are given by bounded automata, and
$G'=\langle s,sx'\rangle$ is amenable by \cite[Theorem~1.2]{BKN}. The group $T_0^{-1}G'T_0$ is dense in
$\cl_{p,q}$, finitely generated and amenable. \qed

\begin{remark}
The closures are conjugate, but in general they are not equal. A computer enumeration shows that on $5$ bits the
group for $(1,4)$ is the same subgroup as the model group for $(1,0)$, and the group for $(1,2)$ is a different subgroup of the same order. So
the closures for $(1,2)$ and $(1,4)$ differ.
\end{remark}

\section{Computer checks}\label{sec:comp}
No step of the proofs uses a computer. As a test, a program computes $|K_n^{p,q}|$ as a permutation group on the
$2^n$ strings with the Schreier--Sims algorithm, for $n\le9$ and the pairs $(1,2)$, $(2,3)$, $(1,4)$,
$(3,4)$, $(2,5)$, $(1,6)$. All 54 orders agree with Theorem~\ref{thm:main}. A second program tests
Theorem~\ref{thm:closures} for $n\le6$ and the pairs $(1,2)$, $(2,1)$, $(1,4)$, $(2,3)$, $(3,4)$, $(5,2)$,
$(1,6)$. It lists $G_n$ and $G'_n$, builds $T_0$ from \eqref{eq:T}, and compares $T_0G_nT_0^{-1}$ with $G'_n$ element
by element. All 42 cases agree.

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of a note that has been public since 20
December 2026 in the repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/structure/macaulay-conjecture} (first commit
\texttt{3b998f7}, dated 20 December 2026, 04:48 UTC). Theorem~\ref{thm:main} and its proof have not
changed since then. Version~2 of the note (22 December 2026, commit \texttt{99c3405}) added
Theorem~\ref{thm:closures} and corrected the ranges of the level in the statements of Lemma~\ref{lem:exp} and
Corollary~\ref{cor:fibre}. The folder also has the two programs of Section~\ref{sec:comp}.

\emph{Use of AI.} The results were discovered with AI research tools, directed by the author. The text of
this paper was written mainly by AI tools.

\emph{Checks.} According to the status paragraph of the note, an independent blind referee checked every step of the proof of
Theorem~\ref{thm:main} by hand, and also the parts of \cite{Mac} that it imports (Theorems 1 and 2, Lemmas 3 and 4,
Corollary 2). Theorem~\ref{thm:closures} was proposed, with an outline of a proof, by an outside
reviewer. An independent referee wrote out the complete proof and found no gap, and a further reader checked it
line by line. The referees, the reviewer and the reader were AI systems, not people. A separate AI referee then checked the present text, found no gap, and
suggested small changes, which were applied. There has been no peer review by a journal.
The author has read the abstract and the introduction. For the proofs the author relies on the Lean proof, and for the amenability on
the cited theorem and the checks by AI referees. No person has checked the proofs line by line.

\emph{Formal proof.} Theorem~\ref{thm:main}, both the equality $K_n^{p,q}=J_n^{p,q}$ and the order, Corollary~\ref{cor:fibre}, and
Theorem~\ref{thm:closures} without the amenability are proved in Lean~4. The results of MacAulay that we quote in
Theorem~\ref{thm:mac} are proved there as well, so nothing is assumed. The proof uses only Lean's three
standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). Not formalized are the amenability of the
dense subgroup, which we take from \cite{BKN}, and the computer checks of Section~\ref{sec:comp}. The files, with
the definitions and the statements in \path{Challenge.lean}, are at
\begin{center}
\url{https://github.com/paglijoh-code/macaulay-palomar}.
\end{center}
They were also written with AI tools. The Lean proof reported in \cite{Liu} is separate work; we have not run it.

\end{document}